\documentclass[11pt,a4paper]{article}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=29mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Siyuan Li},pdftitle={Neither Holroyd-Liggett coloring is a block factor of the other}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\PP}{\mathbb P}
\title{Neither Holroyd--Liggett coloring is a block factor of the other}
\author{Siyuan Li}
\date{}
\begin{document}
\maketitle
\begin{abstract}
On any finite interval of integers, conditioning the Holroyd--Liggett
one-dependent four-coloring to avoid color $4$ gives exactly the law
of their two-dependent three-coloring on that interval. We prove that
neither coloring can be obtained from the other by applying the same
function of a fixed finite window at every site. This answers the
block factor question in Open Problems~(iv) of Holroyd and Liggett.

For the harder direction, from four colors to three, we join two
alternating stretches on different pairs of colors. We count orders
of deleting input letters that keep adjacent letters distinct.
Summed over preimages and marked cuts at output length $n$, this count
must grow faster than $6^n$ and slower than $7^n$. The graph of input
windows lets us splice four alternating stretches in the input.
As long as each has at least two letters, at least seven of their
eight ends can be deleted. Grouping the deletion sequences by the
number of letters removed from each stretch gives a single input
that violates the upper bound.
\end{abstract}

\section{The two laws}

Write $[q]=\{1,\ldots,q\}$. A word is proper if adjacent letters
are distinct. Its building number $B$ is given by $B(\varnothing)=1$,
$B(w)=0$ for improper words, and
\[
 B(w)=\sum_{j=1}^{|w|} B(w^{\widehat j})
\]
for nonempty proper words, where the hat denotes deletion of position
$j$. We consider the two stationary processes of Holroyd and Liggett
on $\Z$, specified on every interval of length $n$ by
\begin{equation}\label{laws}
 \PP(X^{(4)}_{1}\cdots X^{(4)}_{n}=w)=\frac{B(w)}{2^n(n+1)!},
 \qquad
 \PP(X^{(3)}_{1}\cdots X^{(3)}_{n}=w)=\frac{2B(w)}{(n+2)!}
\end{equation}
on their respective alphabets. See \cite[Lemma~9 and the proof of
Theorem~1, equations (8)--(11)]{HL}. The first process is
one-dependent and the second is two-dependent. The formulas show that
conditioning a four-color interval to avoid color $4$ gives the
three-color law on that interval, since the two weights are proportional
on $[3]^n$ \cite[Theorem~4(v)]{HL}. Holroyd and Liggett ask about a local transformation on
the whole line \cite[Open Problems~(iv), p.~39]{HL}.

\begin{theorem}\label{main}
For neither $(a,b)=(4,3)$ nor $(a,b)=(3,4)$ do there exist an integer
$r\ge0$ and a function $F:[a]^{2r+1}\to[b]$ such that
\[
 \big(F(X^{(a)}_{i-r},\ldots,X^{(a)}_{i+r})\big)_{i\in\Z}
 \ \overset{\mathrm{law}}{=}\ X^{(b)} .
\]
\end{theorem}

Padding a window with unused coordinates covers any fixed finite set
of offsets. The question in \cite{HL} about finitary factors, where
the window may depend on the configuration, remains outside our result.

The recursion counts orders of deleting positions that keep the word
proper throughout. Every proper word has positive weight, since one
can always delete from the left. Thus the number of possible proper
outputs of length $n$ required in the direction $(3,4)$ is
$4\cdot3^{n-1}$, while at most $3\cdot2^{n+2r-1}$ input words have
positive probability. This excludes that direction for large $n$.

Assume henceforth that the direction $(4,3)$ is possible. By padding
and stationarity we can use windows $x_i\cdots x_{i+d}$ with $d\ge2$.
Write $f(x)$ for the word obtained by applying the rule to every
successive window of a finite input $x$. Each proper input of length
$n+d$ gives a proper output of length $n$, since an improper output has
zero probability. For any nonnegative function $g$ on $[3]^n$,
equality of laws and \eqref{laws} give
\begin{equation}\label{mass}
 \sum_{x\in[4]^{n+d}} B(x)g(f(x))
 =K_n\sum_{y\in[3]^n} B(y)g(y),\qquad
 K_n=2^{n+d+1}\frac{(n+d+1)!}{(n+2)!}.
\end{equation}
Here $K_n/2^n$ is a polynomial in $n$ bounded below by $1$.
Conversely, the identities for all indicator functions determine
all interval laws, hence all finite-dimensional distributions.

\section{One and two alternating stretches}

We write $A_n\preceq C_n$ for nonnegative sequences if
$A_n\le C(n+1)^D C_n$ with fixed constants $C,D\ge0$ for all
sufficiently large $n$. In particular $\alpha^n\not\preceq\beta^n$
when $\alpha>\beta>0$.

A \emph{pair} is a set of two colors. A proper word on a pair
alternates. For such a word of length $s\ge1$ we have $B=2^{s-1}$,
since only the ends can be deleted until one letter remains.
For distinct pairs $E=\{a,b\}$ and $H=\{a,c\}$ sharing one color, let
$R_n(E,H)$ be the sum of $B(y)$ over proper words of length $n$
with a marked cut into a nonempty word on $E$ followed by a nonempty
word on $H$. A word contributes once for each admissible cut.
The sum is independent of the names of the colors, so we write $R_n$.

\begin{lemma}\label{cuts}
For $n\ge2$,
\[
 \frac{34}{7}\left(\frac{17}{5}\right)^{n-2}
 \le R_n \le
 \frac{82}{5}\left(\frac{24}{7}\right)^{n-2}.
\]
\end{lemma}
\begin{proof}
The two letters across the cut form one of the states $bc,ba,ac$.
Give these states weights $7,5,5$, respectively, and denote by $W_n$
the sum defining $R_n$ with each summand multiplied by its state
weight. We have $W_2=2(7+5+5)=34$.

Expand $W_{n+1}$ by the first deletion. If both parts survive, the
remaining word inherits a cut. Fix this shorter marked word. The
deleted letter can be restored at either outer end, uniquely by
alternation, with the same state. The only other possibilities
restore a letter at an inner end, since deletion strictly inside an
alternating part creates equal neighbors. Extending at an inner end
toggles one letter of the state to the other color of its pair. The
allowed transitions are exactly the edges of
\begin{equation}\label{star}
 ba\ \longleftrightarrow\ bc\ \longleftrightarrow\ ac .
\end{equation}
Each incident edge gives one restoration. These counts distinguish
the deleted position even if the resulting words agree. The total
coefficients of the shorter building numbers in states $bc,ba,ac$
are therefore $2\cdot7+5+5=24$, $2\cdot5+7=17$ and $17$.

If the first deletion removes an entire part, that part is a singleton.
For each choice of side and each of the three states there is exactly
one such marked word, and the surviving part has building number
$2^{n-1}$. This adds $2(7+5+5)2^{n-1}=17\cdot2^n$. Consequently
\[
 \frac{17}{5}W_n \le W_{n+1}
 \le \frac{24}{7}W_n+17\cdot2^n .
\]
Since $17+24\le12\cdot24/7$, we obtain
\[
 W_{n+1}+12\cdot2^{n+1}\le \frac{24}{7}(W_n+12\cdot2^n).
\]
Iteration from $W_2+12\cdot2^2=82$ and $5R_n\le W_n\le7R_n$
gives the bounds.
\end{proof}

For an output pair $E$, let $A_n(E)$ be the left side of
\eqref{mass} for $g(y)=\mathbf{1}_{\{y\in E^n\}}$. For distinct
output pairs $E,H$, let $A_n(E,H)$ denote the corresponding sum
when $g(y)$ counts admissible cuts from $E$ to $H$. These pairs
necessarily share a color. We have $A_n(E)=K_n2^n$ and
$A_n(E,H)=K_n R_n$. Thus
\begin{align}
 4^n &\preceq A_n(E)\preceq 4^n,\label{one}\\
 (34/5)^n &\preceq A_n(E,H)\preceq (48/7)^n.\label{two}
\end{align}
The strict inequalities $6<34/5$ and $48/7<7$ will both be used.

We also record an upper bound for individual inputs. If $u_1,\ldots,u_j$
are disjoint contiguous subwords of a word $x$ of length $N$, of
respective lengths $s_1,\ldots,s_j$, then
\begin{equation}\label{shuffle}
 B(x)\le N!\prod_{i=1}^j\frac{B(u_i)}{s_i!}.
\end{equation}
Indeed a legal deletion order restricts to a legal order on each
interval, since surviving letters there remain contiguous. The
factor $N!/\prod_i s_i!$ counts interleavings with all uncovered
positions unrestricted. In particular, if $j\ge1$, the subwords
alternate and $h=N-\sum_i s_i$, then the multinomial theorem gives
\begin{equation}\label{runs}
 B(x)\le N^h(2j)^{N-h}.
\end{equation}

\section{The graph of preimages}

For each output pair $E$ form a directed graph $G_E$ on the $M$
proper words of length $d$ over $[4]$. A proper word of length $d+1$
whose output lies in $E$ gives an edge from its length-$d$ prefix
to its length-$d$ suffix. Walks of $n$ edges correspond bijectively
to proper inputs counted by $A_n(E)$. The input is read by taking
the first letter of each edge's initial vertex and then the whole
terminal vertex.

Each of the six input pairs gives a bi-infinite alternating input.
Its output is proper and has period two, so it uses exactly one
output pair. The two phases of the input give a directed two-cycle
in the graph of that pair. All six cycles have disjoint vertex sets,
since either phase displays both colors when $d\ge2$.

\begin{lemma}\label{cycles}
Every positive-length closed walk in $G_E$ runs along one of these
two-cycles. For each $E$ exactly two of the six cycles belong to
$G_E$, and some walk visits both. There is only one possible order
of visiting both.
\end{lemma}
\begin{proof}
Repeat a closed walk of length $p$ to obtain a periodic proper
bi-infinite input. If it fails to alternate, some position has
different left and right neighbors, and $p\ge3$. In an interval
of length $kp+2$ there are $k$ interior positions in this residue
class modulo $p$. Delete them in any order. Their immediate
neighbors persist and are distinct, so all $k!$ orders are legal
and each can be completed by deleting from the left. This contradicts
\eqref{one} at $n=kp+2-d$ for large $k$, since $p$ is fixed.
Thus the repeated walk spells an alternating input, proving the
first assertion.

In a walk in $G_E$, each vertex outside the cycles of $G_E$
occurs at most once, since a repeat would give a closed walk.
All visits to a given cycle form one consecutive stretch following
its edges. Indeed, any excursion between two of its vertices could
be closed by a walk along the cycle, contradicting the first
assertion. Likewise two different cycles cannot be reachable from
each other in both directions.

It follows that there are only polynomially many walks of length
$n$. Record the vertices outside cycles and replace each stretch
of cycle vertices, including a single visit, by its first vertex
and its length. The number of records apart from the lengths is
bounded by a graph-dependent constant, and each length is at most
$n+1$. Edges are determined by consecutive vertices. For a walk
visiting at most $j$ cycles, the first letters of its successive
vertices give at most $j$ alternating intervals, with at most
$M+d$ input letters uncovered. A walk avoiding all cycles has
bounded length. Hence for fixed $j\ge1$ the total weight $T_n(j)$ of walks
of length $n$ visiting at most $j$ cycles satisfies
$T_n(j)\preceq (2j)^n$ by \eqref{runs}.

By \eqref{one}, each of the three graphs must admit a walk visiting
at least two cycles. The six cycles are assigned to unique graphs,
so each graph has exactly two. The reachability observation gives
the asserted order.
\end{proof}

Write $P_E,Q_E$ for the input pairs of the two cycles in that order.
We next show that there is a transition from $P_E$ to $Q_E$ with
enough freedom to delete letters independently on its two sides.

\section{Transitions between alternating tails}

Consider a proper bi-infinite input $z$ alternating far to the left
on a pair $P$ and far to the right on a distinct pair $Q$. Put
\[
 u=\max\{j:z_i\in P\text{ for all }i\le j\},\qquad
 v=\min\{j:z_i\in Q\text{ for all }i\ge j\}.
\]
Both indices are finite because each tail uses both its colors.
We have $u\le v$, since two adjacent letters cannot both belong to
$P\cap Q$. We split $z$ into an alternating left tail ending at $u$,
a finite word $J$, and an alternating right tail. If $v\ge u+2$,
take $J=z_{u+1}\cdots z_{v-1}$ and start the right tail at $v$.
Otherwise take $J$ empty and start the right tail at $u+1$, assigning
any overlap to the left tail.

Call the transition \emph{free} if $J$ is nonempty or $P\cap Q$
is empty. In the first case maximality and minimality imply that
the first letter of $J$ lies outside $P$ and its last lies outside
$Q$. Thus in either case we may shorten either alternating tail
at the end next to $J$, keeping both tails nonempty, without creating
a repeated adjacent letter. In the remaining case $J$ is empty
and the tails share one color. As long as each has length at least
two, at least one of their two facing ends can be deleted. This
follows from \eqref{star}, since each state has a neighbor and
deleting an end toggles its letter.

\begin{lemma}\label{free}
For each $E$ there is a free transition from $P_E$ to $Q_E$ whose
bi-infinite output is everywhere in $E$.
\end{lemma}
\begin{proof}
Assume otherwise. In a walk of $n$ edges visiting both cycles,
index the vertices from $0$ to $n$ and let $i$ be the first visit
to the $P_E$ cycle and $j$ the last visit to the $Q_E$ cycle.
Then $i+n-j\le M$. Extend the subwalk from $i$ to $j$ indefinitely
in both directions by following the respective cycles. The resulting
input $z$ agrees with the original input $x$ on
$[i,j+d-1]$ and its output lies in $E$ everywhere.

By assumption $J$ is empty and the two input pairs share one color.
Since $u\ge i+d-1$ and $u\le v\le j$, cutting after $u$ divides
the retained word $x_i\cdots x_{j+d-1}$ into two nonempty alternating
parts on these pairs. Here $d\ge2$ ensures the second part is nonempty.
The retained word of length $s=j+d-i$ therefore contributes
to $R_s$. By \eqref{shuffle} and Lemma~\ref{cuts},
\[
 B(x)\le (n+d)^M R_s
 \le (n+d)^M\frac{82}{5}(24/7)^{s-2}.
\]
The polynomial walk count and the bound for walks visiting at most
one cycle would give $A_n(E)\preceq(24/7)^n$, contrary to \eqref{one}.
\end{proof}

\begin{lemma}\label{middle}
For distinct output pairs $E,H$ there is a transition from $Q_E$
to $P_H$ and an integer $\sigma$ such that the output at window
starts $i<\sigma$ lies in $E$ and at starts $i\ge\sigma$ lies in $H$.
\end{lemma}
\begin{proof}
The sum $A_n(E,H)$ counts, with weight $B(x)$ for the corresponding
input $x$, a walk in $G_E$ followed by one in $G_H$, each of
positive length, sharing the vertex at the cut.
There are polynomially many such marked walks by Lemma~\ref{cycles}
and its proof, including the at most $n-1$ choices for the cut.
If every such walk visited at most three cycles in total, each
input would have at most three alternating stretches covering all
but at most $2M+d$ letters. Indeed, use the first letter of the
initial vertex of each edge in its own walk, so the vertex at the
cut contributes a letter only once. The two graphs have disjoint
sets of cycle vertices. By \eqref{runs} this would give
$A_n(E,H)\preceq6^n$, contrary to \eqref{two}.

Some marked walk therefore visits the cycles of
$P_E,Q_E,P_H,Q_H$ in that order. Retain the portion from a visit
to $Q_E$ in the first walk to a visit to $P_H$ in the second.
Extend to the left along the $Q_E$ cycle and to the right along
the $P_H$ cycle. The original cut gives the required $\sigma$.
\end{proof}

\section{Seven choices of deletion}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Fix distinct output pairs $E,H$. Take the transitions of
Lemmas~\ref{free} and~\ref{middle} in the order
\[
 P_E \xrightarrow{J_1} Q_E \xrightarrow{J_2} P_H \xrightarrow{J_3} Q_H,
\]
where the first and third are free. Fix each of the three
bi-infinite inputs, including the letters immediately to the left
and right of each $J_i$, even when $J_i$ is empty. We construct
finite inputs of the form
\begin{equation}\label{word}
 x=U_1 J_1 U_2 J_2 U_3 J_3 U_4,
\end{equation}
where $U_1,\ldots,U_4$ alternate on the four indicated pairs,
respectively. At every transition require the two adjacent end
letters to be those of the fixed input. Choose and fix also a
leftmost letter of $U_1$ and a rightmost letter of $U_4$ from
their respective pairs. Each $U_i$ now has two prescribed end
letters, fixing precisely the parity of its length.

\paragraph{The output cut.}
Translate the middle input so that its left tail ends at $-1$
and its right tail starts at $|J_2|$, and let $\sigma$ denote the
translated cut of Lemma~\ref{middle}. Use these same coordinates
in \eqref{word}. Require all four lengths to be at least
\[
 L=2d+|\sigma|+|J_2|+4 .
\]
The word $x$ is proper. The subword $U_2J_2U_3$ agrees with the
middle input because its alternating parts match at their inner
ends. Likewise $U_1J_1U_2$ and $U_3J_3U_4$ agree with segments of
the first and third inputs. A window wholly in $U_2J_2U_3$ has
the prescribed output according to its start relative to $\sigma$.
A window starting before $U_2$ is contained in $U_1J_1U_2$ and
starts before $\sigma$. A window ending beyond $U_3$ is contained
in $U_3J_3U_4$ and starts at or after $\sigma$, since its start is
at least $|J_2|+|U_3|-d$. Both sides of the cut contain window
starts. Thus $x$ contributes at least $B(x)$ to $A_{|x|-d}(E,H)$.

\paragraph{Realizing many deletion orders on one word.}
For now keep the end letters of the four alternating words as eight
separate variables, with no length constraint. Deleting at an end
toggles that letter within its pair, leaving the other seven end
letters unchanged. The words $J_i$ stay fixed. There are always
at least seven choices of end that preserve properness at the
transitions. The two extreme ends are unrestricted, as are the
four ends facing $J_1$ and $J_3$ by freeness. Of the two ends
facing $J_2$, both are available if this transition is free, and
otherwise at least one is available by \eqref{star}. These rules
continue to apply after every allowed toggle. Only properness of
the surviving input is needed during deletion.

For an integer $m\ge1$, this gives at least $7^m$ sequences of
$m$ end choices starting from the prescribed letters. Group them by
the four numbers $t_i$ of choices in $U_i$, counting both ends
together. For one vector with $\sum_i t_i=m$ there are at least
$7^m/(m+1)^4$ sequences. Now choose the lengths
\[
 |U_i|=t_i+L+\epsilon_i,\qquad \epsilon_i\in\{0,1\},
\]
where each $\epsilon_i$ enforces the required parity. This produces
a single word \eqref{word} for the entire group. Every sequence in
the group can be carried out on this word. At every step each
alternating word retains at least $L$ letters, so its ends are
distinct positions and deleting one changes only that end letter,
exactly as in the toggle rule.

At the first difference between two sequences they delete different
positions of the same remaining word. Completing each sequence by
successive leftmost deletions therefore gives distinct legal orders.
Writing $n=|x|-d$, we have
\[
 \frac{7^m}{(m+1)^4}\le B(x)\le A_n(E,H),\qquad
 n=m+4L+\sum_{i=1}^4\epsilon_i+\sum_{i=1}^3|J_i|-d .
\]
Thus $n-m$ is bounded independently of $m$. By \eqref{two} this
would imply $7^m\preceq(48/7)^m$, a contradiction.
\end{proof}

\section*{Scope of the formalization}
The accompanying Lean~4 project proves the three-to-four direction
from the finite cylinder identities, for every radius, in
\texttt{ColorBlocks.no\_three\_to\_four}. For the four-to-three
direction it verifies components of the argument, including the
weighted recurrence and bounds for the three states, the count of
seven-way deletion histories with common length requirements, and the
exponential comparisons with the factorial normalization. The passage
from an arbitrary block rule to the alternatives for the growth of
the input weights, including the construction of the three compatible
transitions, is proved here on paper. The Lean verification of this
direction is partial.

\paragraph{AI disclosure.}
Siyuan Li set the research goals and acceptance criteria.
OpenAI Codex with GPT models developed all proofs, wrote the manuscript
and the Lean code, and conducted the internal reviews.
There has been no independent human verification.

\end{document}